\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Irreducible embeddings of the hyperfinite II_1 factor that are not MASA-ergodic: a negative answer to questions of Popa on Kadison's problem},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\id}{\mathrm{id}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vnt}{\mathbin{\overline{\otimes}}}
\newcommand{\III}{\mathrm{III}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\I}{\mathrm{I}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cC}{\mathcal C}

\title{Irreducible embeddings of the hyperfinite \(\II_1\) factor\\ that are not MASA-ergodic:\\ a negative answer to questions of Popa\\ on Kadison's problem}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Kadison asked in 1967 whether an irreducible subfactor \(N\) of a factor \(M\) always contains a maximal abelian subalgebra of \(M\). For separable preduals the answer is yes if there is a faithful normal conditional expectation of \(M\) onto \(N\), by theorems of Popa and Marrakchi. In general it is no, by examples of Ge and Popa in which \(N\) is a free group factor. Popa asked whether it is yes for all irreducible embeddings of the hyperfinite factor \(R\) of type \(\II_1\). We show that it is not. There is an irreducible subfactor \(N\cong R\) of \(M=R\vnt B(\ell^2)\) such that for every abelian von Neumann algebra \(A\subseteq N\) the relative commutant \(A'\cap M\) is of type \(\II\) with centre \(A\). In fact \(A\) and \(M'\) generate the tensor product \(A\vnt M'\) for every such \(A\), although \(N\) and \(M'\) generate all bounded operators. The inclusion is a limit of random isometries between finite-dimensional spaces, and the idea is that of data hiding in quantum information theory. The larger factor can also be a basic construction: there is an irreducible subfactor \(R_0\) of \(R\) such that \(R\) contains no maximal abelian subalgebra of \(\langle R,e_{R_0}\rangle\).

The answer becomes yes after tensoring with \(R\): if a von Neumann algebra \(M\) contains an infinite-dimensional hyperfinite factor \(N\) with separable predual, then there is a maximal abelian subalgebra \(A\) of \(N\vnt R\) such that \(A'\cap(M\vnt R)\) is generated by \(A\) and \(N'\cap M\). It follows that \(R_0\rtimes\Gamma\) contains a maximal abelian subalgebra of the basic construction \(\langle R_0\rtimes\Gamma,e_{R_0}\rangle\) for every outer action of an infinite countable amenable group \(\Gamma\) on \(R_0\cong R\). This is one of the two cases that Popa proposed to check first.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The question}

Let \(N\) be a subfactor of a factor \(M\). If \(N\) contains an abelian von Neumann algebra \(A\) that is maximal abelian in \(M\), that is, \(A'\cap M=A\), then \(N'\cap M\subseteq A\subseteq N\), and so \(N'\cap M=\CC\). In 1967 Kadison asked whether the converse is true: does every \emph{irreducible} subfactor \(N\) of \(M\), that is, one with \(N'\cap M=\CC\), contain a maximal abelian subalgebra of \(M\)? This is Problem~11 in \cite{Kad67}, as quoted in \cite{Pop21}. A subalgebra always has the same unit as the algebra that contains it, and in this introduction all factors have separable preduals.

Popa \cite{Pop81} proved that the answer is yes for factors of type \(\II_1\). It is yes for factors of all types if there is a faithful normal conditional expectation of \(M\) onto \(N\). This was proved by Marrakchi \cite{Mar25,Mar26}, and another proof is due to Zhou \cite{Zho26}. Without an expectation the answer can be no. Ge and Popa \cite[Corollary~5.1]{GP98} showed this for the inclusion of the free group factor \(N=L(\mathbb F_2)\) in the basic construction \(M=\langle N,e_L\rangle\) of an irreducible hyperfinite subfactor \(L\) of \(N\). In this example \(N\) does not even contain a hyperfinite subfactor that is irreducible in \(M\) \cite{Pop21}.

Let \(R\) be the hyperfinite factor of type \(\II_1\). In \cite{Pop21} Popa calls the inclusion \(N\subseteq M\) \emph{MASA-ergodic} if \(N\) contains a maximal abelian subalgebra of \(M\), and \emph{\(R\)-ergodic} if \(N\) contains a subfactor isomorphic to \(R\) that is irreducible in \(M\). He proved that MASA-ergodic inclusions are \(R\)-ergodic if \(N\) is not of type \(\I\) \cite[Theorem~1.2]{Pop21}, and in \cite{Pop20} he asked about the converse. The first question is there whether every irreducible embedding of \(R\) into a factor is MASA-ergodic. The answer is no.

\begin{maintheorem}\label{thm:A}
There are a separable Hilbert space \(H\) and two commuting factors \(N\) and \(B\) on \(H\), both isomorphic to \(R\), such that \(N\) and \(B\) generate \(B(H)\) and the following is true. For every abelian von Neumann algebra \(A\subseteq N\) the map \(a\otimes b\mapsto ab\) extends to an isomorphism of \(A\vnt B\) onto the von Neumann algebra that is generated by \(A\) and \(B\).

Let \(M=B'\). Then \(N\) is an irreducible subfactor of \(M\), \(M\) is isomorphic to \(R\vnt B(\ell^2)\), and for every abelian von Neumann algebra \(A\subseteq N\) the algebra \(A'\cap M\) is of type \(\II\) and its centre is \(A\). In particular \(A'\cap M\) is not abelian, and \(N\) contains no maximal abelian subalgebra of \(M\).
\end{maintheorem}

So each abelian subalgebra of \(N\) lies in \(M\) as if \(N\) and \(M'\) generated the tensor product \(N\vnt M'\), and not \(B(H)\). In Section~\ref{sec:types} we construct inclusions of this kind for many other types: \(N\) and \(M'\) can be all factors \(N_0\vnt R\) and \(B_0\vnt R\) with Araki--Woods factors \(N_0\) and \(B_0\).

On the other hand the answer becomes yes if there is enough room for a copy of \(R\).

\begin{maintheorem}\label{thm:B}
Let \(N\) be an infinite-dimensional hyperfinite factor with separable predual, and let \(M\) be a von Neumann algebra that contains \(N\). There is a maximal abelian subalgebra \(A\) of \(N\vnt R\) such that \(A'\cap(M\vnt R)\) is generated by \(A\) and \((N'\cap M)\otimes1\). If \(N'\cap M=\CC\), then \(A\) is maximal abelian in \(M\vnt R\).
\end{maintheorem}

If \(N\cong R\), then \(N\vnt R\cong N\). So there are irreducible embeddings of \(R\) into \(R\vnt B(\ell^2)\) of both kinds, and an inclusion that is not MASA-ergodic can become MASA-ergodic by tensoring with \(R\).

As examples for his question Popa names the inclusions of \(R\) in the basic construction \(\langle R,e_{R_0}\rangle\) of an irreducible subfactor \(R_0\) of \(R\). He proposes to check two cases first. One of them is \(R=R_0\rtimes\Gamma\) with an infinite amenable group~\(\Gamma\). Here the answer is yes.

\begin{maincorollary}\label{cor:C}
Let \(\Gamma\) be an infinite countable amenable group that acts on \(R_0\cong R\) by outer automorphisms, and let \(N=R_0\rtimes\Gamma\). Then \(N\) contains a maximal abelian subalgebra of \(\langle N,e_{R_0}\rangle\).
\end{maincorollary}

For basic constructions in general the answer is no too.

\begin{maintheorem}\label{thm:D}
There is an irreducible subfactor \(R_0\) of \(R\) such that \(R\) contains no maximal abelian subalgebra of \(\langle R,e_{R_0}\rangle\).
\end{maintheorem}

Popa calls an inclusion \(N\subseteq M\) \emph{MV-ergodic} if for every \(x\in M\) the weakly closed convex hull of the elements \(uxu^*\) with unitary \(u\in N\) contains a scalar multiple of \(1\). He showed that every interpolated free group factor has an MV-ergodic embedding into a properly infinite hyperfinite factor that is not \(R\)-ergodic, and so not MASA-ergodic \cite[Theorem~1.1]{Pop21}. Irreducible hyperfinite subfactors are MV-ergodic. So Theorems~\ref{thm:A} and~\ref{thm:D} also show that MV-ergodic inclusions of factors of type \(\II_1\) in factors of type \(\II_\infty\) need not be MASA-ergodic; this concerns a part of \cite[Problem~7.2]{Pop21}.

The other case that Popa proposes to check is the subfactor \(R_0=L(\Gamma)\) of a crossed product \(R=Q\rtimes\Gamma\), where \(\Gamma\) is an amenable group with infinite conjugacy classes. Here we do not know the answer.

\subsection{The idea of the proofs}

Let \(B=M'\), and let \(A\subseteq N\) be abelian. The commutant of \(A'\cap M\) is the algebra that is generated by \(A\) and \(B\). Its projections describe measurements that are made in two steps: a first observer measures in \(A\), and a second observer, who is told the result, measures in \(B\). If \(A\) is maximal abelian in \(M\), then \(A\) and \(B\) generate \(A'\), and orthogonal vectors can be told apart in this way as well as is possible with operators that commute with \(A\). In quantum information theory it is known that two states of a pair of finite-dimensional systems can be orthogonal and yet nearly indistinguishable for two observers who cannot act jointly \cite{DLT02}. This is called data hiding. Hayden, Leung, Shor and Winter \cite[Section~IV]{HLSW04} obtained it with random unitary matrices, and Lemma~\ref{l:random} is a variant of their construction. Data hiding is impossible for two orthogonal \emph{vectors} in a tensor product of finite-dimensional spaces \cite{WSHV00}. But this theorem concerns the case \(B=N'\), and for us \(B\) is much smaller than \(N'\). We construct \(H\) as the limit of spaces \(\mathsf A^L\otimes \mathsf B^L\otimes \mathsf K_L\). In each step \(\mathsf K_{L-1}\) is mapped into \(\mathsf A_L\otimes \mathsf B_L\otimes \mathsf K_L\) by a random isometry. All information on the vectors of \(\mathsf K_{L-1}\) is then contained in \(\mathsf A_L\otimes \mathsf B_L\), and because of this \(N\) and \(B\) generate \(B(H)\). But it is invisible for the products \(x\otimes y\) of positive operators, and this is the reason for Theorem~\ref{thm:A}.

If the two observers share enough entangled pairs, then the first one can send an unknown state to the second one by teleportation \cite{BBC93}, and so they can measure everything. In Theorem~\ref{thm:B} the algebras \(R\) and \(R'\) contain these pairs. The algebra \(A\) is generated by the unitary elements \(U_g\otimes\overline{U_g}\), where the \(U_g\) are products of clock and shift matrices in \(N\); they commute with each other. The proof is short and does not use random matrices.

For Theorem~\ref{thm:D} we show that it is enough to find a projection \(f\ne0\) in \(R\) such that \(fyf\) is near to \(\tau(y)f\) for all \(y\in R_0\) with \(\|y\|\le1\), uniformly in the operator norm. If \(f\) has a small trace and is free from \(R_0\), then this is true, but then \(f\) and \(R_0\) do not lie in a hyperfinite factor. We construct \(R_0\) and \(R\) as limits of matrix algebras \(Q_n\subseteq P_n\) with \(f\in P_0\). In each step a matrix algebra in random position is added to \(Q_n\). By a theorem of Collins and Male \cite{CM14} it is nearly free from the relative commutant of \(Q_n\) in \(P_n\). The errors in the norm would add up if one treated the steps separately. This is avoided by certificates for the inequality \(fyf\le(\tau(y)+\eps)f\), which consist of three matrices in \(Q_n\) and which can be carried over from one step to the next with almost no loss (Lemmas~\ref{l:forms} and~\ref{l:step}).

\subsection{Hyperfinite subfactors in earlier work}

Theorem~A~(1) of \cite{Mar26} extends the positive answer from subfactors with expectation to all inclusions \(N\subseteq M\) with hyperfinite \(N\). By Theorem~\ref{thm:A} this extension needs an additional assumption. Theorem~\ref{thm:B} gives one for factors \(N\): it holds for \(N\vnt R\subseteq M\vnt R\). In Section~\ref{sec:mar} we describe the step of the proof where the assumption is needed. Theorem~A~(2) of \cite{Mar26}, the positive answer for all inclusions with a faithful normal conditional expectation, does not depend on this step. The equivalence of MASA-ergodicity and \(R\)-ergodicity, which the introduction of \cite{Mar26} deduces from its Theorem~A, needs an additional assumption too.

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. No human has checked it.

\section{Random isometries}\label{sec:random}

Inner products are linear in the first variable. For a vector \(x\) of a finite-dimensional Hilbert space \(E\) let \(x^*\) be the functional \(\langle\,\cdot\,,x\rangle\), so that \(xx^*\) is the projection onto \(\CC x\) if \(\|x\|=1\), and \((x^*\otimes1)(x'\otimes z)=\langle x',x\rangle z\). The normalized trace of a matrix algebra is denoted by \(\tr\).

\begin{lemma}\label{l:random}
Let \(k\ge1\) and \(0<\eta<1\). For all sufficiently large \(d\) there is, with \(s=\lceil d^{3/2}\rceil\), an isometry \(V:\CC^k\to\CC^d\otimes\CC^d\otimes\CC^s\) such that
\begin{align}
\bigl|\,d^2\,\|(x^*\otimes y^*\otimes1)V\kappa\|^2-1\bigr|&\le\eta,\label{e:hide}\\
\bigl|\,s\,\|(1\otimes1\otimes z^*)V\kappa\|^2-1\bigr|&\le\eta\label{e:environment}
\end{align}
for all unit vectors \(\kappa\in\CC^k\), \(x,y\in\CC^d\) and \(z\in\CC^s\).
\end{lemma}

\begin{proof}
A \emph{Gaussian vector} in \(\CC^m\) is a random vector \(g\) whose coordinates are independent, complex Gaussian variables with mean \(0\) and \(\mathbb E|g_i|^2=1\). Then the variables \(|g_i|^2\) are independent and exponentially distributed with mean \(1\), so that \(\mathbb E\,\ee^{r(|g_i|^2-1)}=\ee^{-r}(1-r)^{-1}\le\ee^{r^2}\) for \(|r|\le\frac12\). With \(r=\pm t/2\) this gives
\begin{equation}\label{e:chernoff}
\mathbb P\bigl(\bigl|\|g\|^2-m\bigr|>tm\bigr)\le2\,\ee^{-mt^2/4}\qquad(0<t\le1).
\end{equation}

Let \(X:\CC^k\to\CC^d\otimes\CC^d\otimes\CC^s\) be a random operator whose matrix coefficients are independent variables of this kind. If \(\kappa,x,y,z\) are unit vectors, then \((x^*\otimes y^*\otimes1)X\kappa\) is a Gaussian vector in \(\CC^s\), and \((1\otimes1\otimes z^*)X\kappa\) is a Gaussian vector in \(\CC^d\otimes\CC^d\). Let \(t=\eta/9\) and \(\delta=t/18\). The unit sphere of \(\CC^n\) has a \(\delta\)-net with at most \((3/\delta)^{2n}=(54/t)^{2n}\) points. We choose such nets in \(\CC^k\), \(\CC^d\) and \(\CC^s\). By \eqref{e:chernoff} the probability that one of the inequalities
\begin{equation}\label{e:nets}
\bigl|\,s^{-1}\|(x^*\otimes y^*\otimes1)X\kappa\|^2-1\bigr|\le t,\qquad\bigl|\,d^{-2}\|(1\otimes1\otimes z^*)X\kappa\|^2-1\bigr|\le t
\end{equation}
is violated for some points \(\kappa,x,y,z\) of the nets is at most
\[
2\,(54/t)^{2k+4d}\,\ee^{-st^2/4}+2\,(54/t)^{2k+2s}\,\ee^{-d^2t^2/4}.
\]
Since \(d^{3/2}\le s\le d^{3/2}+1\), this tends to \(0\) for \(d\to\infty\). So for large \(d\) there is an operator \(X\) for which \eqref{e:nets} is true for all points of the nets.

Then \eqref{e:nets} is true for all unit vectors with \(3t\) in place of \(t\). For let \(f(\kappa,x,y)=s^{-1/2}(x^*\otimes y^*\otimes1)X\kappa\), and let \(q\) be the supremum of \(\|f\|\) for unit vectors. If the three vectors are changed by at most \(\delta\), then \(f\) changes by at most \(3\delta q\). So \(q\le\sqrt2+3\delta q\le\sqrt2+q/6\) and \(q<2\), and \(\|f(\kappa,x,y)\|\) differs by less than \(6\delta=t/3\) from a number between \((1-t)^{1/2}\) and \((1+t)^{1/2}\). This implies \(1-3t\le\|f(\kappa,x,y)\|^2\le1+3t\). The second inequality is treated in the same way.

Let \(X_1=(d^2s)^{-1/2}X\) and \(u=3t=\eta/3\). For unit vectors the numbers \(d^2\|(x^*\otimes y^*\otimes1)X_1\kappa\|^2\) and \(s\|(1\otimes1\otimes z^*)X_1\kappa\|^2\) lie in \([1-u,1+u]\). If we add the second numbers for the vectors \(z\) of an orthonormal basis, we get \(1-u\le\|X_1\kappa\|^2\le1+u\). So \(V=X_1(X_1^*X_1)^{-1/2}\) is an isometry. For a unit vector \(\kappa\) we have \(V\kappa=X_1\kappa'\) with \((1+u)^{-1}\le\|\kappa'\|^2\le(1-u)^{-1}\). Hence the two numbers for \(V\) lie between \((1-u)/(1+u)\ge1-\eta\) and \((1+u)/(1-u)\le1+\eta\).
\end{proof}

\section{The construction}\label{sec:construction}

\subsection{The algebras}

We choose integers \(d_j\ge2\) and \(s_j\) and isometries
\[
V_j:\mathsf K_{j-1}\to \mathsf A_j\otimes \mathsf B_j\otimes \mathsf K_j,\qquad \mathsf A_j=\mathsf B_j=\CC^{d_j},\quad \mathsf K_j=\CC^{s_j},\quad \mathsf K_0=\CC\qquad(j\ge1)
\]
one after the other. Let \(D_j=d_1d_2\cdots d_j\) and \(D_0=1\). If \(\mathsf K_{j-1}\) is given, then Lemma~\ref{l:random} with \(\CC^k=\mathsf K_{j-1}\) and
\begin{equation}\label{e:eta}
\eta_j=2^{-j-5}D_{j-1}^{-5}
\end{equation}
gives \(d_j\), \(s_j\) and \(V_j\). Let \(\mathsf A^L=\mathsf A_1\otimes\dots\otimes \mathsf A_L\) and \(\mathsf B^L=\mathsf B_1\otimes\dots\otimes \mathsf B_L\); both have the dimension \(D_L\), and \(\mathsf A^0=\mathsf B^0=\CC\). Let
\[
H_L=\mathsf A^L\otimes \mathsf B^L\otimes \mathsf K_L .
\]
We identify \(H_{L-1}\) with a subspace of \(H_L=(\mathsf A^{L-1}\otimes \mathsf B^{L-1})\otimes(\mathsf A_L\otimes \mathsf B_L\otimes \mathsf K_L)\) by the isometry \(1\otimes V_L\), and we let \(H\) be the completion of the union of the spaces \(H_L\).

An operator \(x\) on \(\mathsf A^L\) acts on \(H_M\) for all \(M\ge L\) as the tensor product of \(x\) with the identity of the other factors. This is compatible with the inclusions, and so \(x\) acts on \(H\). In this way \(B(\mathsf A^L)\) becomes a matrix algebra \(P_L\) on \(H\). In the same way \(B(\mathsf B^L)\) becomes a matrix algebra \(Q_L\) on \(H\). We have \(P_L\subseteq P_{L+1}\) and \(Q_L\subseteq Q_{L+1}\), and all \(P_L\) commute with all \(Q_M\). Let
\[
\cP=\bigcup_LP_L,\qquad\cQ=\bigcup_LQ_L,\qquad N=\cP'',\qquad B=\cQ''.
\]

\begin{lemma}\label{l:irred}
\(N\) and \(B\) generate \(B(H)\). In particular \(N\) and \(B\) are factors.
\end{lemma}

\begin{proof}
Let \(T\) be a self-adjoint operator that commutes with \(N\) and \(B\), and let \(E_L\) be the projection of \(H\) onto \(H_L\). The space \(H_L\) is invariant under \(P_L\) and \(Q_L\), so \(E_L\) commutes with these algebras. Therefore the operator \(E_LTE_L\) on \(H_L\) commutes with \(B(\mathsf A^L)\otimes B(\mathsf B^L)\otimes1\), and it is equal to \(1\otimes1\otimes t_L\) with a self-adjoint operator \(t_L\) on \(\mathsf K_L\), \(\|t_L\|\le\|T\|\). Its compression to \(H_{L-1}\) is given by \(t_{L-1}=V_L^*(1\otimes1\otimes t_L)V_L\). Let \(t_L=\sum_ic_iz_iz_i^*\) with an orthonormal basis \((z_i)\) of \(\mathsf K_L\). For a unit vector \(\kappa\in \mathsf K_{L-1}\)
\[
\langle t_{L-1}\kappa,\kappa\rangle=\sum_ic_i\,\|(1\otimes1\otimes z_i^*)V_L\kappa\|^2 .
\]
By \eqref{e:environment} this differs from the number \(c^{(L)}=\tr(t_L)=s_L^{-1}\sum_ic_i\) by at most \(\eta_L\|T\|\). So \(\|E_{L-1}(T-c^{(L)})E_{L-1}\|\le\eta_L\|T\|\). For a fixed index \(m\) and \(L\to\infty\) we see that the numbers \(c^{(L)}\) converge to a number \(c\) and that \(E_m(T-c)E_m=0\). Since \(m\) is arbitrary, \(T=c\). Hence the commutant of the von Neumann algebra generated by \(N\) and \(B\) is \(\CC\). It contains the centres of \(N\) and of \(B\).
\end{proof}

\subsection{The main estimate}

Let \(\tau\) be the trace on \(\cP\) and on \(\cQ\) that extends the normalized traces of the matrix algebras. For unit vectors \(\alpha\in \mathsf A^L\) and \(\beta\in \mathsf B^L\) let
\begin{equation}\label{e:phi}
\varphi_\alpha(x)=D_L\,\tau(\alpha\alpha^*x)\quad(x\in\cP),\qquad\varphi_\beta(y)=D_L\,\tau(\beta\beta^*y)\quad(y\in\cQ),
\end{equation}
where \(\alpha\alpha^*\in B(\mathsf A^L)=P_L\) and \(\beta\beta^*\in B(\mathsf B^L)=Q_L\). These are states. On \(P_M=B(\mathsf A^L)\otimes B(\mathsf A_{L+1}\otimes\dots\otimes \mathsf A_M)\) the state \(\varphi_\alpha\) is the product of the vector state of \(\alpha\) with the normalized trace.

\begin{proposition}\label{p:main}
The trace \(\tau\) extends to faithful normal tracial states of \(N\) and of \(B\), which we also denote by \(\tau\), and \(N\) and \(B\) are isomorphic to \(R\). Let \(\alpha\in \mathsf A^L\), \(\beta\in \mathsf B^L\) and \(\kappa\in \mathsf K_L\) be unit vectors, let \(\zeta=\alpha\otimes\beta\otimes\kappa\in H_L\), and let \(\eps_L=\frac14D_L^{-3}\). With \eqref{e:phi} for \(x\in N\) and \(y\in B\) we have
\begin{equation}\label{e:main}
\bigl|\langle xy\,\zeta,\zeta\rangle-\varphi_\alpha(x)\varphi_\beta(y)\bigr|\le\eps_L\,\varphi_\alpha(x)\varphi_\beta(y)\qquad(x\in N_+,\ y\in B_+).
\end{equation}
\end{proposition}

\begin{proof}
Let \(\delta_j=4\eta_jD_{j-1}^2=2^{-j-3}D_{j-1}^{-3}\). We first show by induction on \(M\ge L\) that for all unit vectors \(a\in \mathsf A^M\) and \(b\in \mathsf B^M\)
\begin{equation}\label{e:induction}
\prod_{j=L+1}^M(1-\delta_j)\le\frac{\|(a^*\otimes b^*\otimes1)\zeta\|^2}{\varphi_\alpha(aa^*)\,\varphi_\beta(bb^*)}\le\prod_{j=L+1}^M(1+\delta_j),
\end{equation}
where \(\zeta\) is regarded as a vector in \(H_M=\mathsf A^M\otimes \mathsf B^M\otimes \mathsf K_M\); if the denominator is \(0\), then we claim that the numerator is \(0\) too. Note that \(\|(a^*\otimes b^*\otimes1)\zeta\|^2=\langle aa^*\,bb^*\,\zeta,\zeta\rangle\).

For \(M=L\) we have \((a^*\otimes b^*\otimes1)\zeta=\langle\alpha,a\rangle\langle\beta,b\rangle\kappa\), and \(\varphi_\alpha(aa^*)=|\langle\alpha,a\rangle|^2\), \(\varphi_\beta(bb^*)=|\langle\beta,b\rangle|^2\). So the two sides are equal. Let \(M>L\), and suppose that the claim is true for \(M-1\). We write \(d=d_M\), \(D=D_{M-1}\), \(V=V_M\) and \(\eta=\eta_M\). There are decompositions
\[
a=\sum_i\lambda_i\,a_i\otimes x_i,\qquad b=\sum_p\mu_p\,b_p\otimes y_p
\]
with orthonormal vectors \(a_i\in \mathsf A^{M-1}\), \(x_i\in \mathsf A_M\), \(b_p\in \mathsf B^{M-1}\), \(y_p\in \mathsf B_M\) and numbers \(\lambda_i,\mu_p\ge0\) with \(\sum_i\lambda_i^2=\sum_p\mu_p^2=1\). Each sum has at most \(D\) terms. Let \(w_{ip}=(a_i^*\otimes b_p^*\otimes1)\zeta\in \mathsf K_{M-1}\), where \(\zeta\) is regarded as a vector in \(H_{M-1}\), and let \(T_{ip}=d\,(x_i^*\otimes y_p^*\otimes1)V:\mathsf K_{M-1}\to \mathsf K_M\). Since \(\zeta\) as a vector in \(H_M\) is \((1\otimes V)\zeta\), we get
\begin{equation}\label{e:sum}
d\,(a^*\otimes b^*\otimes1)\zeta=\sum_{i,p}\lambda_i\mu_p\,T_{ip}w_{ip}.
\end{equation}
The operators \(T_{ip}\) are almost isometric with orthogonal ranges:
\begin{equation}\label{e:almostiso}
\bigl|\langle T_{ip}\kappa_1,T_{jq}\kappa_2\rangle-\delta_{ij}\delta_{pq}\langle\kappa_1,\kappa_2\rangle\bigr|\le4\eta\,\|\kappa_1\|\,\|\kappa_2\| .
\end{equation}
To see this let \(T_{x,y}=d\,(x^*\otimes y^*\otimes1)V\) for \(x\in \mathsf A_M\) and \(y\in \mathsf B_M\), and consider
\[
\langle T_{x,y}\kappa_1,T_{x',y'}\kappa_2\rangle-\langle x',x\rangle\langle y',y\rangle\langle\kappa_1,\kappa_2\rangle .
\]
This is a sesquilinear form in each of the pairs \((\kappa_1,\kappa_2)\), \((x',x)\) and \((y',y)\). By \eqref{e:hide} its absolute value is at most \(\eta\) if \(x=x'\), \(y=y'\) and \(\kappa_1=\kappa_2\) are unit vectors. If \(|h(v,v)|\le c\) for a sesquilinear form \(h\) and all unit vectors \(v\), then \(|h(v,v')|\le2c\) for all unit vectors \(v,v'\), and even \(|h(v,v')|\le c\) if \(h\) is hermitian. We use this first for the pair \((\kappa_1,\kappa_2)\) with \(x=x'\) and \(y=y'\), where the form is hermitian, then for \((x',x)\) with \(y=y'\), and then for \((y',y)\). The bounds are \(\eta\), \(2\eta\) and \(4\eta\).

By \eqref{e:sum}, \eqref{e:almostiso} and the Cauchy--Schwarz inequality for at most \(D^2\) terms the number \(d^2\|(a^*\otimes b^*\otimes1)\zeta\|^2\) differs from \(\sum_{i,p}\lambda_i^2\mu_p^2\|w_{ip}\|^2\) by at most
\[
4\eta\Bigl(\sum_{i,p}\lambda_i\mu_p\|w_{ip}\|\Bigr)^2\le4\eta D^2\sum_{i,p}\lambda_i^2\mu_p^2\|w_{ip}\|^2=\delta_M\sum_{i,p}\lambda_i^2\mu_p^2\|w_{ip}\|^2 .
\]
By the induction hypothesis \(\|w_{ip}\|^2\) is, up to factors between the two products for \(M-1\), equal to \(\varphi_\alpha(a_ia_i^*)\varphi_\beta(b_pb_p^*)\). The trace preserving conditional expectation of \(P_M\) onto \(P_{M-1}\) maps \(aa^*\) to \(d^{-1}\sum_i\lambda_i^2a_ia_i^*\). Since \(\alpha\alpha^*\in P_{M-1}\), we have \(\sum_i\lambda_i^2\varphi_\alpha(a_ia_i^*)=d\,\varphi_\alpha(aa^*)\), and in the same way \(\sum_p\mu_p^2\varphi_\beta(b_pb_p^*)=d\,\varphi_\beta(bb^*)\). This proves \eqref{e:induction} for \(M\).

We have \(\sum_{j>L}\delta_j\le2^{-L-3}D_L^{-3}\le\frac18D_L^{-3}\). So the products in \eqref{e:induction} lie between \(1-\eps_L\) and \(1+\eps_L\). By the spectral theorem positive elements of \(P_M\) and \(Q_M\) are sums of multiples of projections \(aa^*\) and \(bb^*\). So \eqref{e:main} is true for all positive \(x\in\cP\) and \(y\in\cQ\).

Now let \(\psi\) be a unit vector in \(\mathsf K_0=H_0\). With \(L=0\) and \(y=1\) we get \(\frac34\tau(x)\le\langle x\psi,\psi\rangle\) for all positive \(x\in\cP\). So there is a positive operator \(h\) that commutes with \(\cP\) such that \(\tau(x)=\langle xh\psi,\psi\rangle\) for \(x\in\cP\), and \(\tau\) extends to a normal functional on \(N\). By continuity it is a tracial state. Its support is a central projection, and so it is faithful, because \(N\) is a factor. Hence \(N\) is a finite factor of infinite dimension that is generated by an increasing sequence of matrix algebras, and \(N\cong R\) \cite{MvN43}. The same is true for \(B\). Finally let \(x\in N_+\) and \(y\in B_+\). By Kaplansky's density theorem \(x\) and \(y\) are strong limits of bounded nets of positive elements of \(\cP\) and of \(\cQ\). The products converge strongly, and \(\varphi_\alpha\) and \(\varphi_\beta\) are normal. So \eqref{e:main} is true for \(x\) and \(y\).
\end{proof}

The construction is symmetric in \(N\) and \(B\).

\section{Proof of Theorem~\ref{thm:A}}\label{sec:proofA}

Let \(N\) and \(B\) be the factors of Section~\ref{sec:construction}, and let \(A\subseteq N\) be an abelian von Neumann algebra. Let \(\cC\) be the set of all operators \(T=\sum_ip_ib_i\) with a finite partition \((p_i)\) of \(1\) into projections of \(A\) and with \(b_i\in B\). Two such partitions have a common refinement, and so \(\cC\) is a \(^*\)-algebra. If \(p\ne0\) is a projection in the factor \(N\), then \(b\mapsto pb\) is an injective homomorphism of \(B\subseteq N'\). So the norm of \(T=\sum_ip_ib_i\) is the maximum of the numbers \(\|b_i\|\) with \(p_i\ne0\). This is also the norm of \(\sum_ip_i\otimes b_i\in A\vnt B\). So there is an isometric isomorphism \(\pi\) of \(\cC\) onto a \(\sigma\)-weakly dense \(^*\)-subalgebra of \(A\vnt B\) with \(\pi(\sum_ip_ib_i)=\sum_ip_i\otimes b_i\).

Let \(\zeta=\alpha\otimes\beta\otimes\kappa\) be as in Proposition~\ref{p:main}, and let \(T=\sum_ip_ib_i\in\cC\) with \(b_i\ge0\). By \eqref{e:main}
\begin{equation}\label{e:state}
\bigl|\langle T\zeta,\zeta\rangle-(\varphi_\alpha\otimes\varphi_\beta)(\pi(T))\bigr|\le\eps_L\sum_i\varphi_\alpha(p_i)\varphi_\beta(b_i)\le\eps_L\,\|T\| .
\end{equation}

Let \(v\in H_m\) be a unit vector, and let \(L\ge m\). Since \(H_m\subseteq H_L\), we can write \(v=\sum_{i,p}c_{ip}\zeta_{ip}\) with \(\zeta_{ip}=\alpha_i\otimes\beta_p\otimes\kappa_{ip}\), where \((\alpha_i)\) and \((\beta_p)\) are orthonormal bases of \(\mathsf A^L\) and \(\mathsf B^L\), the \(\kappa_{ip}\) are unit vectors in \(\mathsf K_L\), and \(\sum_{i,p}|c_{ip}|^2=1\). There are \(D_L^2\) terms, so that \(\sum_{i,p}|c_{ip}|\le D_L\). We apply \eqref{e:state} to \(T^*T\) and get for all \(T\in\cC\)
\begin{equation}\label{e:strong}
\|Tv\|\le D_L\max_{i,p}\|T\zeta_{ip}\|\le D_L\Bigl(\max_{i,p}\,(\varphi_{\alpha_i}\otimes\varphi_{\beta_p})(\pi(T)^*\pi(T))+\eps_L\|T\|^2\Bigr)^{1/2}.
\end{equation}
Let \((T_n)\) be a net in the unit ball of \(\cC\) such that \(\pi(T_n)\to0\) strongly. By \eqref{e:strong} \(\limsup_n\|T_nv\|\le D_L\eps_L^{1/2}=\frac12D_L^{-1/2}\) for all \(L\ge m\), and hence \(T_nv\to0\). The vectors \(v\) of this kind are total in \(H\), and so \(T_n\to0\) strongly.

This means that the homomorphism \(\pi^{-1}:\pi(\cC)\to\cC\) is strongly continuous on bounded sets. By Kaplansky's density theorem it extends to a normal homomorphism \(\varrho\) of \(A\vnt B\) into \(B(H)\), and \(\varrho(a\otimes b)=ab\) for \(a\in A\) and \(b\in B\). The range of \(\varrho\) is the von Neumann algebra \(A\vee B\) that is generated by \(A\) and \(B\). The kernel of \(\varrho\) is generated by a central projection of \(A\vnt B\). Since \(B\) is a factor, the centre of \(A\vnt B\) is \(A\otimes1\), and \(\varrho(f\otimes1)=f\) for \(f\in A\). So \(\varrho\) is injective. This proves the first part of the theorem.

Let \(M=B'\). Then \(N\subseteq M\), and \(N'\cap M\) is the commutant of the algebra generated by \(N\) and \(B\). So \(N'\cap M=\CC\) by Lemma~\ref{l:irred}. The algebra \(A\vee B\cong A\vnt B\) is of type \(\II_1\), and its centre is \(A\). Therefore its commutant \(A'\cap B'=A'\cap M\) is of type \(\II\) and has the same centre \(A\).

Finally \(M\) is the commutant of the factor \(B\cong R\) on a separable Hilbert space. If \(M\) were finite, then \(N\) would contain a maximal abelian subalgebra of \(M\) by Popa's theorem \cite{Pop81}, and this is not so. So \(M\) is of type \(\II_\infty\), the \(B\)-module \(H\) is isomorphic to \(L^2(B)\otimes\ell^2\), and \(M\cong R\vnt B(\ell^2)\). \qed

\section{Proof of Theorem~\ref{thm:B} and Corollary~\ref{cor:C}}\label{sec:proofB}

Let \(N\) be as in Theorem~\ref{thm:B}. There is an increasing sequence of matrix algebras \(P_L\cong M_{D_L}(\CC)\) in \(N\) with \(P_0=\CC\) that generates \(N\); see \cite{MvN43} for factors of type \(\II_1\) and \cite{EW76} for infinite factors. We write \(P_L=S_1\otimes\dots\otimes S_L\) with \(S_j=P_{j-1}'\cap P_j\cong M_{k_j}(\CC)\).

For \(k\ge1\) let \(u\) be the diagonal matrix with the entries \(1,\omega,\dots,\omega^{k-1}\), \(\omega=\ee^{2\pi\ii/k}\), and let \(v\) be the cyclic permutation matrix in \(M_k(\CC)\). The unitary matrices \(U_{(m,n)}=u^mv^n\) with \((m,n)\in(\ZZ/k)^2\) are an orthonormal basis of \(M_k(\CC)\) for the inner product \(\tr(xy^*)\), and \(U_gU_hU_g^*=c(g,h)U_h\) with numbers \(c(g,h)\) of absolute value~\(1\). Let \(G\) be the direct sum of the groups \((\ZZ/k_j)^2\), \(j\ge1\), and let \(G^L\) be the sum of the first \(L\) of them. For \(g=(g_1,\dots,g_L)\in G^L\) let \(U_g=U_{g_1}U_{g_2}\cdots U_{g_L}\in P_L\) with \(U_{g_j}\in S_j\). Then
\begin{equation}\label{e:weyl}
U_gU_hU_g^*=c(g,h)\,U_h\qquad(g,h\in G)
\end{equation}
with numbers \(c(g,h)\) of absolute value \(1\), and the elements \(U_g\) generate \(N\).

We realize \(R\) as the infinite tensor product of the algebras \(M_{k_j}(\CC)\) with respect to the traces, and let \(R_L\) be the product of the first \(L\) of them. For \(g\in G^L\) let \(\overline U_g\in R_L\) be the tensor product of the complex conjugates of the matrices \(U_{g_j}\). The \(\overline U_g\) with \(g\in G^L\) are an orthonormal basis of \(R_L\) for the trace \(\tau\) of \(R\), and \(\overline U_g\,\overline U_h\,\overline U_g^{\,*}=\overline{c(g,h)}\,\overline U_h\). Therefore the unitary elements
\[
w_g=U_g\otimes\overline U_g\in N\vnt R\qquad(g\in G)
\]
commute with each other. Let \(A\) be the abelian von Neumann algebra that they generate.

Let \(x\in M\vnt R\) commute with \(A\). For \(h\in G\) let \(x_h=(\id\otimes\tau)(x(1\otimes\overline U_h^{\,*}))\in M\). Let \(E_L\) be the tensor product of the identity of \(M\) with the trace preserving conditional expectation of \(R\) onto \(R_L\). Then
\begin{equation}\label{e:fourier}
E_L(x)=\sum_{h\in G^L}x_h\otimes\overline U_h .
\end{equation}
For \(g\in G\) we have \(\overline U_g^{\,*}\,\overline U_h^{\,*}\,\overline U_g=\overline{c(g,h)}\,\overline U_h^{\,*}\), and from \(x=w_gxw_g^*\) it follows that
\[
x_h=U_g\,(\id\otimes\tau)\bigl(x(1\otimes\overline U_g^{\,*}\,\overline U_h^{\,*}\,\overline U_g)\bigr)U_g^*=\overline{c(g,h)}\,U_gx_hU_g^* .
\]
By \eqref{e:weyl} \(U_gU_h^*U_g^*=\overline{c(g,h)}\,U_h^*\). So the element \(y_h=x_hU_h^*\) satisfies \(U_gy_hU_g^*=y_h\) for all \(g\in G\), and hence \(y_h\in N'\cap M\). Now \eqref{e:fourier} says that
\[
E_L(x)=\sum_{h\in G^L}(y_h\otimes1)\,w_h .
\]
So \(E_L(x)\) belongs to the von Neumann algebra that is generated by \((N'\cap M)\otimes1\) and \(A\). For \(L\to\infty\) the elements \(E_L(x)\) converge to \(x\) \(\sigma\)-weakly, because \(\|\omega\circ E_{R_L}-\omega\|\to0\) for all \(\omega\in R_*\), where \(E_{R_L}\) is the expectation of \(R\) onto \(R_L\). So \(x\) belongs to this algebra. Conversely the elements of \((N'\cap M)\otimes1\) commute with \(A\). This proves the statement on \(A'\cap(M\vnt R)\). For \(M=N\) it says that \(A\) is maximal abelian in \(N\vnt R\). \qed

\begin{proof}[Proof of Corollary~\ref{cor:C}]
The factor \(N=R_0\rtimes\Gamma\) is of type \(\II_1\) and hyperfinite, since \(\Gamma\) is amenable \cite{Con76}. Let \(J\) be the canonical involution of \(L^2(N)\). The algebra \(M_1=\langle N,e_{R_0}\rangle\) is the commutant of \(JR_0J\), and so \(N'\cap M_1=J(R_0'\cap N)J=\CC\), because the action is outer. By a theorem of Ocneanu \cite{Ocn85} the given action \(\sigma\) is cocycle conjugate to the action \(\sigma\otimes\id\) on \(R_0\vnt R\). So there is an isomorphism of \(N\) onto \((R_0\vnt R)\rtimes_{\sigma\otimes\id}\Gamma=N\vnt R\) that maps \(R_0\) onto \(R_0\vnt R\). The basic construction for \(R_0\vnt R\subseteq N\vnt R\) is \(M_1\vnt R\). So the inclusions \(N\subseteq M_1\) and \(N\vnt R\subseteq M_1\vnt R\) are isomorphic, and Theorem~\ref{thm:B} can be applied.
\end{proof}

The proof works for every irreducible subfactor \(R_0\) of a hyperfinite factor \(N\) of type \(\II_1\) for which the pair \(R_0\subseteq N\) is isomorphic to \(R_0\vnt R\subseteq N\vnt R\).

\section{Basic constructions}\label{sec:basic}

Let \(Q\) be a subfactor of a factor \(P\) of type \(\II_1\) with separable predual, and let \(J\) be the canonical involution of \(L^2(P)\). The algebra \(\langle P,e_Q\rangle\) is the commutant of \(JQJ\) on \(L^2(P)\), and \(P'\cap\langle P,e_Q\rangle=J(Q'\cap P)J\). The commutant \(JPJ\) of \(P\) is finite. In the example of Theorem~\ref{thm:A} the commutant \(N'\) is of type \(\II_\infty\): by symmetry no abelian von Neumann algebra in \(B\) is maximal abelian in \(N'\), and if \(N'\) were finite, then this would contradict Popa's theorem \cite{Pop81} for the irreducible subfactor \(B\) of \(N'\). This does not depend on the representation of \(M\): in another one \(N'\) is replaced by an algebra that has a corner isomorphic to \(bN'b\) with a projection \(b\ne0\) of \(B\), and \(bN'b\) is infinite too, because \(1\) is a finite sum of projections that are equivalent in \(B\) to subprojections of \(b\). So this example is no basic construction, and Theorem~\ref{thm:D} needs another argument.

\subsection{A sufficient condition}

\begin{proposition}\label{p:projection}
Let \(P\) be a factor of type \(\II_1\) with separable predual, and let \(Q\) be a subfactor of \(P\) of type \(\II_1\). Suppose that there are a projection \(f\ne0\) in \(P\) and a number \(\eps<\frac12\) such that
\begin{equation}\label{e:compress}
\|fyf-\tau(y)f\|\le\eps\,\|y\|\qquad\text{for all selfadjoint }y\in Q.
\end{equation}
Then \(P\) contains no maximal abelian subalgebra of \(\langle P,e_Q\rangle\).
\end{proposition}

\begin{proof}
Let \(A\subseteq P\) be an abelian von Neumann algebra with \(A'\cap\langle P,e_Q\rangle=A\). Then \(A\) and \(JQJ\) generate \(A'\). Let \(u\in Q\) be a selfadjoint unitary element with \(\tau(u)=0\). We regard \(f\) and \(fu\) as vectors in \(L^2(P)\). Let \(T=\sum_ip_iJb_iJ\) with a finite partition \((p_i)\) of \(1\) into projections of \(A\) and with selfadjoint \(b_i\in Q\), \(\|b_i\|\le1\). Then \(Tx=\sum_ip_ixb_i\) for \(x\in P\), and
\[
\langle Tf,f\rangle=\sum_i\tau(p_i\,fb_if),\qquad\langle T(fu),fu\rangle=\sum_i\tau(p_i\,fub_iuf).
\]
By \eqref{e:compress} each of these numbers differs from \(\sum_i\tau(b_i)\tau(p_if)\) by at most \(\eps\sum_i\tau(fp_if)=\eps\,\tau(f)\). These operators \(T\) are the selfadjoint elements of the unit ball of a weakly dense \(*\)-subalgebra of \(A'\), and the difference of the vector functionals of \(f\) and \(fu\) is hermitian. So by Kaplansky's density theorem these functionals on \(A'\) have at most the distance \(2\eps\,\tau(f)\) in norm.

We decompose \(L^2(P)=\int^\oplus H_x\,d\mu(x)\) with respect to \(A\), so that \(A'\) is the algebra of all decomposable operators, and write \(f=(\xi_x)\) and \(fu=(\xi_x')\). For two vectors the trace norm of \(\xi\xi^*-\xi'\xi'^*\) is
\[
\bigl((\|\xi\|^2+\|\xi'\|^2)^2-4|\langle\xi,\xi'\rangle|^2\bigr)^{1/2}\ge\|\xi\|^2+\|\xi'\|^2-2|\langle\xi,\xi'\rangle| .
\]
Integration gives \(2\eps\,\tau(f)\ge\|f\|_2^2+\|fu\|_2^2-2\sup_a|\langle af,fu\rangle|\), where \(a\) runs through the unit ball of \(A\). Here \(\|f\|_2^2=\|fu\|_2^2=\tau(f)\), and by \eqref{e:compress} \(|\langle af,fu\rangle|=|\tau(a\,fuf)|\le\|fuf\|\,\tau(f)\le\eps\,\tau(f)\). So \(\eps\ge\frac12\).
\end{proof}

If \(f\) is free from \(Q\), then \eqref{e:compress} holds with \(\eps=2\tau(f)+2\tau(f)^{1/2}\); this follows from Lemma~\ref{l:forms} with \(B=\CC\) as in the proof of Lemma~\ref{l:start}, and it is not the best constant. For example one can take \(P=Q*L(\ZZ)\). This gives inclusions of the kind that Ge and Popa found, and Popa \cite[Theorem~0.2]{Pop25} proved that this \(P\) does not even contain a hyperfinite subfactor that is irreducible in \(\langle P,e_Q\rangle\). He uses a property of \(Q\subseteq P\) that he calls compressibility: averages over finitely many unitary elements of \(P\) bring all matrices over \(Q\) of norm at most \(1\) as near as one wants to matrices of numbers, uniformly for all sizes. He also shows that no diffuse subalgebra of \(R\) has this property. There are no matrices over \(Q\) in \eqref{e:compress}. This is why we can construct a hyperfinite \(P\) in which a projection is so nearly free from \(Q\) that \eqref{e:compress} holds.

\subsection{Quadratic forms on free products}

Let \(A_1\) and \(A_2\) be finite von Neumann algebras with faithful normal tracial states that agree on a common von Neumann subalgebra \(B\), and let \(\mathcal A=A_1*_BA_2\) be their free product with amalgamation over \(B\). We write \(E_B\) and \(E_{A_2}\) for the conditional expectations of \(\mathcal A\) that preserve the trace.

\begin{lemma}\label{l:forms}
Let \(g\in B\) and \(R_i\in A_i\) be positive and invertible with \(E_B(R_i)\le g\) for \(i=1,2\). Then \(S=R_1^{-1}+R_2^{-1}-g^{-1}\) is positive, and \(E_{A_2}((S+\delta)^{-1})\le R_2\) for all \(\delta>0\).
\end{lemma}

\begin{proof}
The space \(L^2(\mathcal A)\) is the orthogonal sum of \(L^2(B)\) and of the spaces \(H_1\) and \(H_2\), where \(H_i\) is the closed span of the reduced words that begin with an element of \(A_i\cap\ker E_B\). All three are \(B\)-modules. If \(\zeta\in L^2(B)\oplus H_2\), then \((R_1-E_B(R_1))\zeta\in H_1\), and so
\begin{equation}\label{e:form}
\langle R_1\zeta,\zeta\rangle=\langle E_B(R_1)\zeta,\zeta\rangle\le\langle g\zeta,\zeta\rangle .
\end{equation}
In the same way \(\langle R_2\zeta,\zeta\rangle\le\langle g\zeta,\zeta\rangle\) for \(\zeta\in L^2(B)\oplus H_1\). Let \(e\) be the projection onto \(L^2(A_2)\subseteq L^2(B)\oplus H_2\). It commutes with \(R_2\), and \(H_1\) is orthogonal to its range.

For a positive invertible operator \(R\) we have \(\langle R^{-1}\eta,\eta\rangle\ge2\operatorname{Re}\langle\eta,\zeta\rangle-\langle R\zeta,\zeta\rangle\) for all \(\eta\) and \(\zeta\). Let \(\eta=\eta_0+\eta_1+\eta_2\) with \(\eta_0\in L^2(B)\) and \(\eta_i\in H_i\). We use this for \(R_1\) with \(\zeta=g^{-1}(\eta_0+\eta_2)\), and for \(R_2\) and the vector \((1-e)\eta\) with \(\zeta=g^{-1}\eta_1\). By \eqref{e:form} we get
\[
\langle R_1^{-1}\eta,\eta\rangle\ge\langle g^{-1}(\eta_0+\eta_2),\eta_0+\eta_2\rangle,\qquad\langle R_2^{-1}(1-e)\eta,(1-e)\eta\rangle\ge\langle g^{-1}\eta_1,\eta_1\rangle .
\]
The sum of the right-hand sides is \(\langle g^{-1}\eta,\eta\rangle\). Therefore \(\langle S\eta,\eta\rangle\ge\langle R_2^{-1}e\eta,e\eta\rangle\ge0\). For \(\xi\in L^2(A_2)\) and \(\delta>0\) it follows that
\[
\langle(S+\delta)^{-1}\xi,\xi\rangle=\sup_\eta\bigl(2\operatorname{Re}\langle\xi,\eta\rangle-\langle(S+\delta)\eta,\eta\rangle\bigr)\le\sup_\eta\bigl(2\operatorname{Re}\langle\xi,e\eta\rangle-\langle R_2^{-1}e\eta,e\eta\rangle\bigr)\le\langle R_2\xi,\xi\rangle .
\]
The left-hand side is \(\langle E_{A_2}((S+\delta)^{-1})\xi,\xi\rangle\). This proves the second statement.
\end{proof}

The lemma is a version with inequalities of the subordination theorem of Voiculescu and Biane for the free additive convolution. For selfadjoint elements \(x_i\) of \(A_i\) and an element \(b\) of \(B\) with a positive and invertible imaginary part this theorem gives \(\omega_1,\omega_2\in B\) such that the elements \(R_i=(\omega_i-x_i)^{-1}\) satisfy \(E_B(R_1)=E_B(R_2)=g\), \(R_1^{-1}+R_2^{-1}-g^{-1}=b-x_1-x_2\) and \(E_{A_2}((b-x_1-x_2)^{-1})=R_2\); see \cite[Theorem~3.8]{Voi00}, \cite[Theorem~2.2]{BMS17} and the papers cited there.

\subsection{Certificates}

Let \(t=\frac1{36}\), let \(f\in M_{36}(\CC)\) be a projection of rank \(1\), so that \(\tau(f)=t\), and let \(X=-\Lambda(1-f)\) with a number \(\Lambda>0\) that is chosen in Lemma~\ref{l:start}. Let \(P\) be a matrix algebra that contains \(M_{36}(\CC)\), and let \(Q\) be a matrix algebra in \(P\); all algebras have the same unit. We say that \(Q\subseteq P\) is \emph{good with the bound} \(\eps\) if the following is true for every finite von Neumann algebra \(F\) with a faithful normal tracial state and every selfadjoint \(y\in Q\vnt F\) with \(\|y\|\le1\). There are selfadjoint elements \(\omega_1,\omega_2,g\) of \(Q\) with \(\|\omega_2\|\le9\) such that \(g\), \(\omega_1-X\) and \(\omega_2-y\) are positive and invertible and
\begin{equation}\label{e:cert}
E_Q\bigl((\omega_1-X)^{-1}\bigr)\le g,\quad E_Q\bigl((\omega_2-y)^{-1}\bigr)\le g,\quad\omega_1+\omega_2-g^{-1}\le\tau(y)+\eps .
\end{equation}
Here \(E_Q\) is the conditional expectation of \(P\) or of \(Q\vnt F\) onto \(Q\) that preserves the trace. We call the triple \((\omega_1,\omega_2,g)\) a \emph{certificate} for \(y\). The case \(F=\CC\) gives what we need:

\begin{lemma}\label{l:good}
If \(Q\subseteq P\) is good with the bound \(\eps\), then \(\|fyf-\tau(y)f\|\le\eps\,\|y\|\) for all selfadjoint \(y\in Q\).
\end{lemma}

\begin{proof}
We can assume that \(\|y\|\le1\). For \(F=\CC\) the second inequality in \eqref{e:cert} says that \((\omega_2-y)^{-1}\le g\). So \(\omega_2-y\ge g^{-1}\), and \(\omega_1-X\ge0\). The sum of these inequalities is \(X+y\le\omega_1+\omega_2-g^{-1}\le\tau(y)+\eps\). Since \(fXf=0\), we get \(fyf\le(\tau(y)+\eps)f\). The same is true for \(-y\).
\end{proof}

\begin{lemma}\label{l:start}
If \(\Lambda\) is large enough, then \(\CC\subseteq M_{36}(\CC)\) is good with the bound \(0.39\).
\end{lemma}

\begin{proof}
Let \(y\in F\) be selfadjoint with \(\|y\|\le1\), and let \(a=\tau(y)\) and \(b=y-a\). Then \(\|b\|\le2\) and \(\tau(b^2)\le1\). Let \(\omega_2=a+8\) and \(g=\tau((\omega_2-y)^{-1})=\tau((8-b)^{-1})\). Since \((8-b)^{-1}=\frac18+\frac1{64}b+\frac1{64}b^2(8-b)^{-1}\) and \(8-b\ge6\), we have \(g\le\frac18(1+\frac1{48})\), and so \(g^{-1}\ge8(1-\frac1{48})=8-\frac16\). Moreover \(g\ge\frac1{10}\). Let \(\theta=10^{-4}\) and \(\omega_1=(t+\theta)g^{-1}\). Then
\[
\tau\bigl((\omega_1-X)^{-1}\bigr)=\frac t{\omega_1}+\frac{1-t}{\omega_1+\Lambda}\le\frac{t\,g}{t+\theta}+\frac1\Lambda\le g
\]
if \(\Lambda\) is so large that \(\Lambda^{-1}\le\frac{\theta}{10(t+\theta)}\). Finally
\[
\omega_1+\omega_2-g^{-1}=a+8-(1-t-\theta)g^{-1}\le a+\tfrac16+8(t+\theta)\le a+0.39 .\qedhere
\]
\end{proof}

The next lemma is the main step. If \(Q\) is enlarged by a matrix algebra in general position, then certificates for \(Q\) give certificates for the larger algebra with almost the same bound.

\begin{lemma}\label{l:step}
Let \(Q\subseteq P\) be good with the bound \(\eps\le\frac12\), and let \(0<\delta\le1\) and \(k\ge2\). Let \(C=Q'\cap P\). There are a number \(m\) and a unitary element \(V\) of \(C\otimes M_m(\CC)\), where \(m\) is a multiple of \(k\) and \(M_k(\CC)\) is regarded as a subalgebra of \(M_m(\CC)\), with the following properties. Let \(D=V(1\otimes M_k(\CC))V^*\subseteq C\otimes M_m(\CC)\). Then \(Q\otimes D\subseteq P\otimes M_m(\CC)\) is good with the bound \(\eps+2\delta\), and for all \(x\in C\) with \(\tau(x)=0\) the conditional expectation of \(x\otimes1\) onto the commutant of \(D\) has a norm \(\|\cdot\|_2\) of at most \(\frac2k\|x\|_2\).
\end{lemma}

\begin{proof}
Let \(V_m\) be random unitary elements of \(C\otimes M_m(\CC)\) with the Haar distribution. In \(C\otimes M_m(\CC)\) the algebras \(C\otimes1\) and \(1\otimes M_k(\CC)\) commute, and their joint distribution does not depend on \(m\). So for \(m\to\infty\) the pair of algebras \(C\otimes1\) and \(V_m(1\otimes M_k(\CC))V_m^*\) converges strongly in probability to the pair of the algebras \(C\) and \(M_k(\CC)\) in their reduced free product: the normalized traces and the norms of all noncommutative polynomials in elements of the two algebras converge. This is the theorem of Collins and Male on the strong asymptotic freeness of Haar unitary matrices \cite[Theorem~1.4]{CM14}. It is stated there for sequences of matrices of all sizes. Here the sizes are multiples of a fixed number, and one can use the estimate of Parraud \cite[Theorem~1.1]{Par22}, which holds for each size. The convergence holds also for polynomials with coefficients in a fixed matrix algebra, because isomorphisms of \(C^*\)-algebras are completely isometric. Let \(\mathcal D=Q\otimes(C*M_k(\CC))\). It contains \(P=Q\otimes C\) and \(\widehat Q=Q\otimes M_k(\CC)\), and these algebras are free with amalgamation over \(Q\). Let \(\varrho_m:\widehat Q\to P\otimes M_m(\CC)\) be the homomorphism \(z\otimes z'\mapsto z\otimes V_m(1\otimes z')V_m^*\). We write \(E_{\widehat Q}\) for the conditional expectation onto \(\widehat Q\) that preserves the trace, for \(\mathcal D\) and for all other finite algebras that contain \(\widehat Q\).

Let \(\mathcal W\) be the set of all selfadjoint \(\omega\in \widehat Q\) with \(\|\omega\|\le30\) and \(\omega-X\ge\delta\) in \(\mathcal D\). This is a compact set. For \(\omega\in\mathcal W\) the spectrum of \(\varrho_m(\omega)-X\) converges to that of \(\omega-X\) in probability, and the elements \(\varrho_m^{-1}\bigl(E_{\varrho_m(\widehat Q)}((\varrho_m(\omega)-X)^{-1})\bigr)\) of \(\widehat Q\) converge to \(E_{\widehat Q}((\omega-X)^{-1})\), because \(\lambda\mapsto\lambda^{-1}\) is a uniform limit of polynomials on \([\frac\delta2,30+\Lambda]\) and the expectations are given by traces. Since \(\mathcal W\) is compact, both are uniform in \(\omega\in\mathcal W\). So with a probability that tends to \(1\) we have for all \(\omega\in\mathcal W\)
\begin{equation}\label{e:model}
\varrho_m(\omega)-X\ge\tfrac\delta2,\qquad E_{\varrho_m(\widehat Q)}\bigl((\varrho_m(\omega)-X)^{-1}\bigr)\le\varrho_m\bigl(E_{\widehat Q}((\omega-X)^{-1})\bigr)+\frac{\delta}{10(30+\Lambda)} .
\end{equation}
Let \((W_h)\) be an orthonormal basis of \(M_k(\CC)\) of unitary matrices for the trace, with \(W_1=1\). The conditional expectation onto the commutant of \(M_k(\CC)\) is \(x\mapsto k^{-2}\sum_hW_hxW_h^*\). In the free product \(\tau(x^*W_hxW_h^*)=0\) for \(x\in C\) with \(\tau(x)=0\) and \(h\ne1\). So the square of the norm \(\|\cdot\|_2\) of the expectation of \(x\) is \(k^{-2}\|x\|_2^2\), and with a probability that tends to \(1\) the last statement of the lemma is true for \(V=V_m\). We fix an \(m\) and a \(V=V_m\) for which both this and \eqref{e:model} are true, and write \(\varrho=\varrho_m\).

Let \(F_0\) be a finite von Neumann algebra, and let \(y\in\varrho(\widehat Q)\vnt F_0\) be selfadjoint with \(\|y\|\le1\). We write \(y=(\varrho\otimes\id)(\hat y)\) with \(\hat y\in \widehat Q\vnt F_0=Q\vnt F\), \(F=M_k(\CC)\otimes F_0\). Since \(Q\subseteq P\) is good, there are \(\omega_1,\omega_2,g\in Q\) as in \eqref{e:cert} for \(\hat y\). Let
\[
\widehat g=E_{\widehat Q}\bigl((\omega_2-\hat y)^{-1}\bigr),\qquad\widehat\omega_1=\tau(y)+\eps+\delta+\widehat g^{\,-1}-\omega_2 .
\]
We have \(\omega_2-\hat y\le10\), so \(\widehat g\ge\frac1{10}\), and \(\|\widehat\omega_1\|\le30\). In \(\mathcal D\) we apply Lemma~\ref{l:forms} with \(B=Q\), \(A_1=P\), \(A_2=\widehat Q\), \(R_1=(\omega_1-X)^{-1}\) and \(R_2=\widehat g\). The hypotheses are satisfied, since \(E_Q(\widehat g)=E_Q((\omega_2-\hat y)^{-1})\le g\). Here
\[
S=\omega_1-X+\widehat g^{\,-1}-g^{-1}\le\tau(y)+\eps-\omega_2+\widehat g^{\,-1}-X=\widehat\omega_1-X-\delta .
\]
So \(\widehat\omega_1-X\ge S+\delta\ge\delta\). This means that \(\widehat\omega_1\in\mathcal W\), and \(E_{\widehat Q}((\widehat\omega_1-X)^{-1})\le E_{\widehat Q}((S+\delta)^{-1})\le \widehat g\).

Let \(T=\varrho(\widehat\omega_1)-X\). By \eqref{e:model} \(\frac\delta2\le T\le30+\Lambda\) and \(E_{\varrho(\widehat Q)}(T^{-1})\le\varrho(\widehat g)+\frac\delta{10(30+\Lambda)}\le(1+\frac\delta{30+\Lambda})\varrho(\widehat g)\). Since \(T+\delta\ge(1+\frac\delta{30+\Lambda})T\), it follows that \(E_{\varrho(\widehat Q)}((T+\delta)^{-1})\le\varrho(\widehat g)\). So the elements \(\varrho(\widehat\omega_1)+\delta\), \(\omega_2\) and \(\varrho(\widehat g)\) of \(\varrho(\widehat Q)=Q\otimes D\) have all the properties in \eqref{e:cert} for \(y\), with the bound \(\eps+2\delta\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:D}}

Let \(P_0=M_{36}(\CC)\) and \(Q_0=\CC\). By Lemma~\ref{l:start} and Lemma~\ref{l:step} with \(k=n+2\) and \(\delta=2^{-n}/40\) we find matrix algebras \(P_n\) and \(Q_n\) with \(P_n\subseteq P_{n+1}\), \(Q_n\subseteq Q_{n+1}\) and \(Q_n\subseteq P_n\) such that \(Q_n\subseteq P_n\) is good with a bound that is less than \(0.39+0.1=0.49\). The union of the \(P_n\) has a unique tracial state. Let \(P\) be the factor of type \(\II_1\) that it generates in the corresponding representation, and let \(Q\subseteq P\) be the subfactor that is generated by the algebras \(Q_n\). Both are hyperfinite, and so they are isomorphic to~\(R\).

Let \(x\in Q'\cap P\) with \(\tau(x)=0\). For \(\theta>0\) there are an \(n\) and an \(x'\in P_n\) with \(\|x-x'\|_2\le\theta\) and \(\tau(x')=0\), and \(n\) can be as large as we want. We can replace \(x'\) by its conditional expectation onto \(Q_n'\cap P_n\), because \(x\) commutes with \(Q_n\). By Lemma~\ref{l:step} the conditional expectation of \(x'\) onto \(Q_{n+1}'\cap P_{n+1}\) has a norm of at most \(\frac2{n+2}\|x'\|_2\), and its distance from \(x\) is at most \(\theta\). So \(\|x\|_2\le\theta+\frac2{n+2}(\|x\|_2+\theta)\). Hence \(x=0\), and \(Q\) is irreducible in~\(P\).

By Lemma~\ref{l:good} and Kaplansky's density theorem \(\|fyf-\tau(y)f\|\le0.49\,\|y\|\) for all selfadjoint \(y\in Q\). So \(P\) contains no maximal abelian subalgebra of \(\langle P,e_Q\rangle\) by Proposition~\ref{p:projection}. \qed

The remark after the proof of Corollary~\ref{cor:C} shows that this pair \(Q\subseteq P\) is not isomorphic to \(Q\vnt R\subseteq P\vnt R\).

\section{Remarks}\label{sec:remarks}

\subsection{The step where an assumption is needed}\label{sec:mar}

The proof of \cite[Theorem~A~(1)]{Mar26} uses the following statement \cite[Lemma~1.1]{Mar26}. Let \(P\) be a finite-dimensional subalgebra of \(M\), and let \(\xi\in M_*\). Then there is an abelian subalgebra \(A\) of \(P\) with
\begin{equation}\label{e:mar}
\|\xi|_{A'\cap M}\|-\|\xi|_{P'\cap M}\|\le c\,\bigl(\|\xi\|-\|\xi|_{P'\cap M}\|\bigr),
\end{equation}
where \(c=\frac12\). The proof of this inequality uses the equality \(\|\xi\|=\|\xi-\xi\circ E\|+\|\xi\circ E\|\) for a normal conditional expectation \(E\) of \(M\) onto a subalgebra. In general the right-hand side can be larger. An example is \(P=M_2(\CC)\otimes1\) in \(M=M_2(\CC)\otimes M_4(\CC)\) and
\[
\xi(x)=\Tr(hx),\qquad h=\frac1{2\sqrt3}\sum_{k=1}^3\sigma_k\otimes e_{k0},
\]
with the Pauli matrices \(\sigma_k\) and the matrix units \(e_{kl}\), \(0\le k,l\le3\). Since \(h^*h=\frac14\,1\otimes e_{00}\), we have \(\|\xi\|=\Tr|h|=1\), and \(\xi=0\) on \(P'\cap M=1\otimes M_4(\CC)\). A maximal abelian subalgebra of \(P\) is spanned by \(1\) and \(\sigma_n=\sum_kn_k\sigma_k\) with a unit vector \(n\in\RR^3\). The restriction of \(\xi\) to \(A'\cap M=A\otimes M_4(\CC)\) is given by \(\frac1{2\sqrt3}\,\sigma_n\otimes\sum_kn_ke_{k0}\), and its norm is \(1/\sqrt3>\frac12\). So for this \(P\) and \(\xi\) the inequality \eqref{e:mar} needs \(c\ge1/\sqrt3\).

If \eqref{e:mar} were true with a constant \(c<1\) that does not depend on \(P\), \(M\) and \(\xi\), then the iteration in \cite[Section~1]{Mar26} would give the statement for all hyperfinite \(N\). So Theorem~\ref{thm:A} shows that there is no such constant. One can also see this directly. Let \(M=M_n(\CC)\otimes1\otimes B(K)\) on \(\CC^n\otimes\CC^n\otimes K\) with \(\dim K\ge n^2\), and \(P=M_n(\CC)\otimes1\otimes1\). Let \(\zeta_+\) and \(\zeta_-\) be unit vectors that have as their states on \(B(\CC^n\otimes\CC^n)\) the normalized traces on the symmetric and on the antisymmetric tensors, and let \(\xi(x)=\langle x\zeta_+,\zeta_-\rangle\) for \(x\in M\). The norm of such a functional on a von Neumann algebra is the fidelity \(\Tr\,|\varrho_+^{1/2}\varrho_-^{1/2}|\) of the two states on its commutant, where \(\varrho_+\) and \(\varrho_-\) are their density matrices there. This gives \(\|\xi\|=1\), \(\xi=0\) on \(P'\cap M\), and \(\|\xi|_{A'\cap M}\|=\bigl(\frac{n-1}{n+1}\bigr)^{1/2}\) for every maximal abelian subalgebra \(A\) of \(P\). So \(c\ge\bigl(\frac{n-1}{n+1}\bigr)^{1/2}\) for all \(n\ge2\).

Part~(2) of \cite[Theorem~A]{Mar26} does not depend on \eqref{e:mar}. If there is a faithful normal conditional expectation of \(M\) onto \(N\), then by \cite[Theorem~B]{Mar26} there is a hyperfinite subalgebra \(P\) of \(N\) with expectation and with \(P'\cap M=N'\cap M\), and by \cite[Theorem~E~(1) and Corollary~10.8]{Mar25} there is a maximal abelian subalgebra \(A\) of \(P\) such that \(A'\cap M\) is generated by \(A\) and \(P'\cap M\). The proof of Zhou \cite[Theorem~G]{Zho26} for the case that \(N'\cap M\) is the centre of \(N\) is independent of this.

\subsection{Factors of other types}\label{sec:types}

An \emph{Araki--Woods factor} is an infinite tensor product \(\bigotimes_j(M_{l_j}(\CC),\chi_j)\) with respect to faithful states \(\chi_j\). Examples are \(R\), \(B(\ell^2)\), the Powers factors and the hyperfinite factor of type \(\III_1\).

\begin{proposition}\label{p:types}
Let \(N_0\) and \(B_0\) be Araki--Woods factors. There are commuting factors \(N\cong N_0\vnt R\) and \(B\cong B_0\vnt R\) on a separable Hilbert space \(H\) that generate \(B(H)\), such that for every abelian von Neumann algebra \(A\subseteq N\) the map \(a\otimes b\mapsto ab\) extends to an isomorphism of \(A\vnt B\) onto \(A\vee B\). So \(N\) is an irreducible subfactor of \(M=B'\), and for every abelian von Neumann algebra \(A\subseteq N\) the centre of \(A'\cap M\) is \(A\), and \(A'\cap M\) is not abelian.
\end{proposition}

\begin{proof}
Let \(N_0\) and \(B_0\) be given by the states \(\chi_j\) of \(M_{l_j}(\CC)\) and \(\chi_j'\) of \(M_{l_j'}(\CC)\). We repeat the construction with \(\mathsf A_j=\CC^{l_j}\otimes\CC^{m_j}\) and \(\mathsf B_j=\CC^{l_j'}\otimes\CC^{m_j}\). On \(B(\mathsf A_j)\) we use the state \(\chi_j\otimes\tr\) with the density matrix \(\rho_j\), and on \(B(\mathsf B_j)\) the state \(\chi_j'\otimes\tr\) with the density matrix \(\rho_j'\). They take the place of the traces. The changes are the following.

\emph{Lemma~\ref{l:random}.} Let \(\rho\) and \(\rho'\) be the density matrices for given \(\chi\), \(\chi'\) and \(m\), on spaces of the dimensions \(d=lm\) and \(d'=l'm\), and let \(s=\lceil m^{3/2}\rceil\). For large \(m\) there is an isometry \(V:\CC^k\to\CC^d\otimes\CC^{d'}\otimes\CC^s\) with \eqref{e:environment} and
\begin{equation}\label{e:hide2}
\bigl|\,\|(x^*\otimes y^*\otimes1)V\kappa\|^2-\langle\rho x,x\rangle\langle\rho'y,y\rangle\bigr|\le\eta\,\langle\rho x,x\rangle\langle\rho'y,y\rangle
\end{equation}
for unit vectors \(\kappa\) and \(z\) and all \(x\in\CC^d\), \(y\in\CC^{d'}\). For this we take \(X_1=s^{-1/2}(\rho^{1/2}\otimes\rho'^{1/2}\otimes1)X\). Then \((x^*\otimes y^*\otimes1)X_1=s^{-1/2}((\rho^{1/2}x)^*\otimes(\rho'^{1/2}y)^*\otimes1)X\), and the first half of the proof does not change. For a Gaussian vector \(g\) in \(\CC^d\otimes\CC^{d'}\) the number \(\|(\rho^{1/2}\otimes\rho'^{1/2})g\|^2\) is a sum \(\sum_iq_i|g_i|^2\) with \(q_i\ge0\), \(\sum_iq_i=1\) and \(q_i\le m^{-2}\). As before one finds that it differs from \(1\) by more than \(t\) with a probability of at most \(2\,\ee^{-m^2t^2/4}\). This replaces \eqref{e:chernoff} in the second half.

\emph{Lemma~\ref{l:irred}} does not change.

\emph{Proposition~\ref{p:main}.} Let \(D_j\) be the maximum of the dimensions of \(\mathsf A^j\) and \(\mathsf B^j\), and let \(\varphi\) and \(\varphi'\) be the product states on \(\cP\) and \(\cQ\). Let \(\varphi_\alpha\) be the product of the vector state of \(\alpha\) on \(P_L\) with the states \(\chi_j\otimes\tr\), \(j>L\). If \(\rho^{(L)}\) is the density matrix of \(\varphi\) on \(P_L\) and \(k_\alpha=\alpha\alpha^*(\rho^{(L)})^{-1/2}\), then \(\varphi_\alpha(x)=\varphi(k_\alpha^*xk_\alpha)\). In the proof of \eqref{e:induction} we take the decompositions
\[
(1\otimes\rho_M^{1/2})a=\sum_i\lambda_i\,a_i\otimes x_i,\qquad(1\otimes\rho_M'^{1/2})b=\sum_p\mu_p\,b_p\otimes y_p
\]
with orthonormal systems, and \(T_{ip}=((\rho_M^{-1/2}x_i)^*\otimes(\rho_M'^{-1/2}y_p)^*\otimes1)V\). Then \((a^*\otimes b^*\otimes1)\zeta=\sum_{i,p}\lambda_i\mu_pT_{ip}w_{ip}\), \eqref{e:almostiso} follows from \eqref{e:hide2}, and \(\sum_i\lambda_i^2\varphi_\alpha(a_ia_i^*)=\varphi_\alpha(aa^*)\). The rest of the argument does not change. As before \(\varphi\) extends to a normal state on the factor \(N\). It is faithful. For if \(x\in P_L\) and \(z\in N\), then \(\varphi(xz)=\varphi(zx_1)\) with \(x_1=\rho^{(L)}x(\rho^{(L)})^{-1}\). So if \(\varphi(y^*y)=0\), then \(\varphi((yx)^*yx)=\varphi(y^*yx(x^*)_1)=0\) by the Cauchy--Schwarz inequality. This means that the left ideal of all \(y\in N\) with \(\varphi(y^*y)=0\) is also a right ideal, and since \(N\) is a factor, it is \(0\). So \(N\) is isomorphic to \(\bigotimes_j(B(\mathsf A_j),\chi_j\otimes\tr)=N_0\vnt R\). The same is true for \(B\).

\emph{Section~\ref{sec:proofA}} does not change up to the statement that \(\varrho\) is an isomorphism. The centre of \(A'\cap M=(A\vee B)'\) is the centre \(A\) of \(A\vee B\). If \(A'\cap M\) were abelian, it would be equal to \(A\), and \(A\vee B=A'\) would be of type \(\I\). But \(A\vnt B\) is not of type \(\I\), since \(B\) is not.
\end{proof}

\subsection{Local measurements}\label{sec:locc}

Proposition~\ref{p:main} has another consequence. Let \(\alpha\in \mathsf A^L\) and \(\beta\in \mathsf B^L\) be fixed unit vectors, and for a unit vector \(\kappa\in \mathsf K_L\) let \(\zeta_\kappa=\alpha\otimes\beta\otimes\kappa\). Let \(T_1,\dots,T_n\) be positive operators with \(\sum_iT_i=1\), each of which is a finite sum of products \(xy\) with \(x\in N_+\) and \(y\in B_+\). The algebraic tensor product of \(N\) and \(B\) is embedded in \(B(H)\), and so the numbers \(\varphi_\alpha(x)\varphi_\beta(y)\) of all products \(xy\) that occur have the sum \(1\). Therefore \eqref{e:main} implies
\[
\sum_i\bigl|\langle T_i\zeta_\kappa,\zeta_\kappa\rangle-\langle T_i\zeta_{\kappa'},\zeta_{\kappa'}\rangle\bigr|\le2\eps_L=\tfrac12D_L^{-3}
\]
for all unit vectors \(\kappa,\kappa'\in \mathsf K_L\). So the vectors \(\zeta_\kappa\) cannot be told apart by such measurements. Among them are all measurements that two observers can make by acting on \(N\) and on \(B\) and by telling each other their results. If \(\kappa\) and \(\kappa'\) are orthogonal, then \(\zeta_\kappa\) and \(\zeta_{\kappa'}\) are orthogonal vectors for the irreducible algebra generated by \(N\) and \(B\), and a joint measurement tells them apart with certainty. For vectors in a tensor product of two finite-dimensional spaces this cannot happen \cite{WSHV00}. Pairs of commuting factors that generate \(B(H)\) without being commutants of each other are studied in quantum information theory as bipartite systems without Haag duality; see \cite{LSW26}.

\end{document}